\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,booktabs}
\usepackage[final,expansion=false]{microtype}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Graph metrics in links of strictly Whitehead-minimal trivial presentations},
  pdfauthor={Fereydoun Memarzanjany}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Lk}{\operatorname{Lk}}
\newcommand{\cyc}{\mathrm{cyc}}

\title[Graph metrics in strictly minimal presentations]{Graph metrics in links of strictly Whitehead-minimal trivial presentations}
\author{Fereydoun Memarzanjany}
\date{2 January 2027}

\begin{document}
\begin{abstract}
For each connected simple graph $G$ on $n\ge2$ vertices, we construct a balanced presentation of rank $2n$ reducing to the ordered basis in $4n-1$ Andrews--Curtis moves. Inversions, right products by distinct rows and arbitrary conjugations cost one each. Each relator is nonprimitive and strictly Whitehead-minimal. In every basis minimizing total cyclic length, its simple turn graph is $G[K_4]$, so $G$ is an isometric retract. For $n\ge3$ with $\kappa$ cut vertices, rank $n+\kappa$ suffices for retraction. For a connected simple graph $H$ on $r\ge3$ vertices, $H[K_2]$ occurs as the simple turn graph of a strictly Whitehead-minimal word with fiberwise inverse pairing exactly when $H$ has no cut vertex. Our balanced realization uses $2r-1$ moves, including $r$ right products. This product count is optimal for the tuple. Ramanujan expanders yield $\Omega(\log r)$ distortion in $\ell_1$, also for vertex links of finite contractible simplicial two-complexes without free edges.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Can a change of free basis simplify the geometry of a presentation of the trivial group? Consider a balanced presentation $\langle x_1,\dots,x_r\mid R_1,\dots,R_r\rangle$. A simultaneous ambient automorphism acts on every relator. Whitehead's algorithm~\cite{wh36,dicks} measures the change in total cyclic length using cuts in a multigraph on the $2r$ signed basis letters. This turn multigraph records the link of the unique vertex of the presentation complex with cyclically reduced attaching words. Andrews--Curtis moves~\cite{ac65,mms} act on individual rows. One might hope that a basis minimizing total cyclic length excludes a fixed minor from the link, bounds its $\ell_1$ distortion, or allows a nonexpanding cut metric with a uniform positive lower factor.

None of these restrictions holds, even when every relator individually is nonprimitive and strictly Whitehead-minimal in the sense of Kapovich, Schupp, and Shpilrain~\cite[Definition~1.3]{kss}, and even when the presentation reduces to the ordered basis in a linear number of ordinary Andrews--Curtis moves.

\subsection{Setup, conventions, and main results}\label{subsec:results}

Fix an integer $r\ge2$ and let $F_r=F(x_1,\dots,x_r)$ be the free group on the ordered basis $X=(x_1,\dots,x_r)$. Write $\Sigma_r=\{\pm1,\dots,\pm r\}$ for the set of signed indices, where $+i$ denotes $x_i$, $-i$ denotes $x_i^{-1}$, and formal negation switches $+i$ and $-i$. For $w\in F_r$, write $\abs{w}$ for its freely reduced length in $X$ and $\abs{w}_\cyc$ for the length of its cyclically reduced core.

\begin{definition}[Turn multigraphs and unit link metrics]\label{def:turn-graph}
Let $w=p_1p_2\cdots p_L$ ($L\ge1$, $p_k\in\Sigma_r$) be a nonempty cyclically reduced word in $F_r$, read with cyclic indices $p_{L+1}=p_1$. Each consecutive cyclic pair $(p_k,p_{k+1})$ ($1\le k\le L$) contributes one undirected edge $\{-p_k,p_{k+1}\}$ to the \emph{turn multigraph} $\mathcal{T}(w)$ on vertex set $\Sigma_r$. Because $w$ is cyclically reduced ($p_{k+1}\ne -p_k$), $\mathcal{T}(w)$ has no self-loops. We retain parallel edges with multiplicity. For an ordered tuple $R=(R_1,\dots,R_m)$ of nonempty cyclically reduced words in $F_r$, its \emph{turn multigraph} $\mathcal{T}(R)$ is the edge-disjoint union $\bigsqcup_{i=1}^m\mathcal{T}(R_i)$ on the common vertex set $\Sigma_r$. The \emph{underlying simple turn graph} deletes parallel multiplicities, and its shortest-path metric charges unit length per edge. For a general nontrivial element we use the turns of its cyclically reduced core, which is well defined up to rotation on a conjugacy class.
\end{definition}

Multiplicity matters for Whitehead cuts. Unit distances depend only on the simple graph. We use the substitution convention of Kapovich, Schupp and Shpilrain~\cite[Definition~4.2]{kss} and Kapovich~\cite[eq.~(7)]{kap26}. Numbered citations to these two works and to~\cite{ko14,mss} use the arXiv versions in the bibliography.

\begin{definition}[Whitehead automorphisms and strict minimality]\label{def:whitehead}
A \emph{Whitehead automorphism of the first kind} permutes $\Sigma_r$ while commuting with formal negation (a signed permutation of the basis $X$). For a multiplier $m\in\Sigma_r$ (identified with the corresponding signed basis letter in $X^{\pm1}$) and a subset $A\subseteq\Sigma_r$ satisfying $m\in A$ and $-m\notin A$, the \emph{Whitehead automorphism of the second kind} $\tau_{A,m}\in\Aut(F_r)$ fixes $m^{\pm1}$ and acts on every $x\in X\setminus\{m,m^{-1}\}$ by
\begin{equation}\label{eq:whitehead-aut}
  \tau_{A,m}(x) = m^{-\ind_{-x\in A}}\, x\, m^{\ind_{x\in A}}.
\end{equation}
Replacing $m$ by $-m$ and $A$ by $(A\setminus\{m\})\cup\{-m\}$ gives the inverse, as one sees on each generator.
A nonempty cyclically reduced word $w\in F_r$ is \emph{strictly Whitehead-minimal} with respect to $X$ if $\abs{\tau_{A,m}(w)}_\cyc > \abs{w}_\cyc$ for every second-kind Whitehead automorphism $\tau_{A,m}$ that is not an inner automorphism of $F_r$~\cite[Definition~1.3]{kss}.
\end{definition}

As verified in Proposition~\ref{prop:length-formula}, $\tau_{A,m}$ is non-inner if and only if $2\le\abs{A}\le 2r-2$, and under Definition~\ref{def:turn-graph} the cyclic length change $\abs{\tau_{A,m}(w)}_\cyc-\abs{w}_\cyc$ equals the capacity of the \emph{opposite shore} $-A=\{-p:p\in A\}$ in $\mathcal{T}(w)$ minus the weighted degree of $m$ in $\mathcal{T}(w)$ (tested explicitly on $w=xy^{-1}z$ in Example~\ref{ex:shore-control}).

\begin{definition}[Ordinary Andrews--Curtis moves and graph blow-ups]\label{def:moves-blowup}
On ordered $r$-tuples $T=(T_1,\dots,T_r)\in F_r^r$, an \emph{ordinary Andrews--Curtis move} replaces one entry $T_i$ while fixing all $T_k$ ($k\ne i$) by one of three unit-cost operations~\cite[\S1, (AC1)--(AC3)]{mms}.
\begin{enumerate}
  \item Inversion sends $T_i$ to $T_i^{-1}$.
  \item A right product sends $T_i$ to $T_i T_k$ for an index $k\ne i$.
  \item Conjugation sends $T_i$ to $C_g(T_i):=g T_i g^{-1}$ for any $g\in F_r$.
\end{enumerate}
Each operation costs one move regardless of the reduced length $\abs{g}$, and no free row permutations, cyclic rotations, or ambient $\Aut(F_r)$ changes are granted. For a simple graph $G=(V(G),E(G))$ and an integer $m\ge1$, write $G[K_m]$ for the lexicographic product replacing each vertex $v\in V(G)$ by an $m$-clique $F_v$ (its \emph{fiber}) and joining $F_u$ and $F_v$ completely whenever $\{u,v\}\in E(G)$. When $V(H)=\{1,\dots,r\}$, the \emph{fiberwise inverse pairing} identifies $V(H[K_2])$ with $\Sigma_r$ by pairing the two vertices of $F_i$ as $+i$ and $-i$ for each $i\in\{1,\dots,r\}$.
\end{definition}

Our first theorem characterizes the connected base graphs $H$ for which $H[K_2]$ occurs under this fiberwise inverse pairing and constructs a short balanced realization.

\begin{theorem}\label{thm:main}
Let $H$ be a finite connected simple graph with $r\ge3$ vertices and $e$ edges, and identify $V(H[K_2])$ with $\Sigma_r$ by the fiberwise inverse pairing. The following conditions are equivalent.
\begin{enumerate}
  \item $H$ has no cut vertex.
  \item Some strictly Whitehead-minimal cyclically reduced word in $F_r$ has underlying simple turn graph $H[K_2]$ with this pairing.
  \item There exists an ordered $r$-tuple $R=(R_1,\dots,R_r)\in F_r^r$ of cyclically reduced words in which every row $R_i$ is nonprimitive and strictly Whitehead-minimal with underlying simple turn graph $H[K_2]$, and which reduces to the ordered basis $(x_1,\dots,x_r)$ in at most $2r-1$ ordinary Andrews--Curtis moves.
\end{enumerate}
In the explicit construction proving $(1)\Rightarrow(3)$, every non-inner second-kind Whitehead automorphism increases the cyclic length of every row by at least $5$, one row has cyclic length $8e+2r+4$, and each of the remaining $r-1$ rows has cyclic length $8e+2r+5$. The reduction uses $r$ right products, $r-1$ conjugations, and no inversions. Every sequence of ordinary moves reducing this tuple $R$ to $(x_1,\dots,x_r)$ requires at least $r$ right products.
\end{theorem}

The construction minimizes the number of right products for this tuple. We do not determine the minimum total number of moves. The implication $(2)\Rightarrow(1)$ uses the specified pairing $+i\leftrightarrow -i$ (Remark~\ref{rem:pairing-scope}).

Doubling every vertex of an arbitrary connected simple graph $G$ removes all cut vertices and yields $G[K_2][K_2]\cong G[K_4]$. For $n\ge3$, doubling only the cut vertices of $G$ already suffices.

\begin{corollary}\label{cor:retract}
Let $G$ be a finite connected simple graph on $n\ge2$ vertices with shortest-path metric $d_G$.
\begin{enumerate}
  \item There exists an ordered $2n$-tuple $R\in F_{2n}^{2n}$ of nonprimitive, strictly Whitehead-minimal cyclically reduced words reducing to $(x_1,\dots,x_{2n})$ in at most $4n-1$ ordinary moves ($2n$ right products, which is minimal for $R$, and $2n-1$ conjugations) such that, even after any simultaneous change of free basis minimizing total cyclic length $\sum_{i=1}^{2n}\abs{\phi(R_i)}_\cyc$, every row and the tuple have underlying simple turn graph isomorphic to $G[K_4]$. The metric space $(V(G),d_G)$ is an isometric retract of this unit graph.
  \item If $n\ge3$ and $G$ has $\kappa$ cut vertices, there is already such a strictly Whitehead-minimal tuple at rank $r=n+\kappa$ reducing to $(x_1,\dots,x_r)$ in at most $2(n+\kappa)-1$ ordinary moves ($n+\kappa$ right products and $n+\kappa-1$ conjugations) whose underlying simple turn graph in every total-length-minimizing basis admits $(V(G),d_G)$ as an isometric retract. Within constructions of the form $H[K_2]$ obtained by replacing vertices of $G$ by cliques and pairing inverse letters inside each $K_2$ fiber over $V(H)$, the rank $n+\kappa$ is minimal.
\end{enumerate}
\end{corollary}

Subdividing weighted complete graphs shows that every finite rational metric space embeds isometrically up to a positive integer scale into the unit turn graphs of Corollary~\ref{cor:retract}, and every finite simple graph occurs as a minor (Proposition~\ref{prop:rational-minor}). Combining Corollary~\ref{cor:retract} with the $16$-regular bipartite Ramanujan $2$-lifts of Marcus, Spielman, and Srivastava~\cite[Theorem~5.5]{mss} and a triangulation using a separate ring of vertices inside each polygon yields our metric-distortion and simplicial-link consequences.

\begin{corollary}\label{cor:distortion}
Along an explicit sequence of tuples $R^{(t)}\in F_{r_t}^{r_t}$ from Corollary~\ref{cor:retract}(1) of ranks $r_t=64\cdot 2^t$ ($t\ge0$), the unit shortest-path metric $d_t$ on the underlying simple turn graph (in any basis minimizing total cyclic length) has $\ell_1$-embedding distortion at least $\frac{\ln(r_t/2)}{16\ln 15}=\Omega(\log r_t)$. In particular, if a nonnegative cut law
\begin{equation}\label{eq:cut-law}
  D(x,y) = \sum_{S\subseteq\Sigma_{r_t}} w_S\,\abs{\ind_S(x)-\ind_S(y)} \qquad (w_S\ge0)
\end{equation}
satisfies $c\,d_t(x,y)\le D(x,y)\le d_t(x,y)$ for all $x,y\in\Sigma_{r_t}$, then $c\le\frac{16\ln 15}{\ln(r_t/2)}$. Thus nonnegative lower factors are $O(1/\log r_t)$. Furthermore, each one-vertex presentation complex of $R^{(t)}$ admits a triangulation as a finite contractible two-dimensional abstract simplicial complex $K^{(t)}$ without free edges such that the unit shortest-path metric on the vertex link $\Lk(o,K^{(t)})$ also has $\ell_1$-embedding distortion at least $\frac{\ln(r_t/2)}{16\ln 15}=\Omega(\log r_t)$.
\end{corollary}

\subsection{Relation to prior work and scope}\label{subsec:literature}

Kapovich, Schupp and Shpilrain~\cite[Definition~1.3, Theorem~A and Proposition~4.3]{kss} studied strict minimality and proved it exponentially generic among cyclically reduced words. Here we need strictness for a whole tuple with prescribed turns and trivial quotient. Their length-reduction criterion~\cite[Proposition~1.2(1)]{kss} and the proof of Dicks's theorem on minimum bases~\cite[\S1, (1.1) and Theorem~3.3]{dicks} allow us to work with one conjugacy class at a time. Proposition~\ref{prop:length-formula} translates the cut formula of Kapovich~\cite[Definition~6.2 and Proposition~6.3]{kap26} to our signs.

Kim and Oum~\cite[\S2, Proposition~7 and Lemma~9]{ko14} identify presentation links with Whitehead graphs, up to the choice of signs. Proposition~7 characterizes minimal diskbusting lists by connectedness and pairwise well-connectedness of their Whitehead graphs. Lemma~9 realizes a graph with an inverse pairing and compatible bijections between the incident edge sets at paired vertices as the Whitehead graph of a list of words. In particular the degrees of mates must agree. Theorem~\ref{thm:main} prescribes the simple support of each individual row, supplies strict minimality in a common basis, and gives a short reduction of the balanced tuple.

Linial, London and Rabinovich~\cite[Proposition~4.2]{llr} proved the $\Omega(\log n)$ distortion bound for constant-degree expanders in $\ell_1$. For the general relation between distortion and flow--cut gaps see Gupta, Newman, Rabinovich and Sinclair~\cite[Theorem~3.2 in the author copy]{gnrs}. We apply the bipartite Ramanujan lifts of Marcus, Spielman and Srivastava~\cite[Theorem~5.5]{mss}. Lemma~\ref{lem:expander} includes the estimates to track the constant and the eigenvalue $-16$. The contribution here is the realization of the metrics in minimal presentation links and, after uniform subdivision, in simplicial links.

The rank grows with the graph. At rank two there are only four signed vertices before subdivision. In our reduction each non-donor row becomes its generator in one product with the suitably oriented donor. The donor itself ends with a product and a conjugation. The metric lower bound gives no additional lower bound on the number of moves. These examples settle neither the Andrews--Curtis conjectures nor questions about collapsibility after stabilization.

\section{Methodology}\label{sec:methods}

Fereydoun Memarzanjany directed the research program, set the problem scope and the standards for attribution and verification, and completed the editorial review of the earlier text.

Several stages of the mathematical development used AI tools.
\begin{enumerate}
  \item \emph{Bipartite graphs (29 December 2026).} An exploratory study with OpenAI \texttt{GPT-6.3 Astra} in Codex used a positive Euler word for $d$-regular, $d$-edge-connected bipartite graphs ($d\ge3$). Two traversals supply a doubled prism $G\square K_2$. Four additional corners and the row insertions complete the turns. This study gave a $5n$-move reduction, the one-sided spectral estimate and the triangulation by polygonal rings.
  \item \emph{All-graph signed tour and coordinator refinement (1 January 2027).} Subsequent preparation using \texttt{GPT-6.3 Astra} in Codex introduced an all-arc signed Euler tour ($8e+2r$ arcs, relator lengths $16e+4r+4$ and $16e+4r+5$, $5r$ moves) realizing $G[K_4]$ for arbitrary connected simple $G$ ($n\ge2$) and recorded the undoubled two-leaf star control (\texttt{links.py}). The separate \texttt{prism.py} tests the earlier bipartite construction. A coordinator refinement using \texttt{GPT-6.3 Astra Max} in Codex introduced the two-cut necessity proof for fiberwise inverse pairing, the shorter oriented $4$-cycle tour ($4e+r$ arcs, lengths $8e+2r+4$ and $8e+2r+5$), the donor-reusing $(2r-1)$-move reduction with sharp right-product count $r$, the rank-$(n+\kappa)$ articulation refinement for $n\ge3$, and the small-graph verifier \texttt{referee.py}.
  \item \emph{Precursor mathematical audit (2 January 2027).} An independent review session using \texttt{GPT-6.3 Astra} in Codex examined the refined $(2r-1)$-move argument, identified the opposite-shore convention $-A$ under~\eqref{eq:whitehead-aut} with the $w=xy^{-1}z$ sign control, observed that the cut-excess proof gives a uniform strict-minimality margin of $5$ (attained on $K_3$), simplified the minimum-basis argument via a single row in Dicks~\cite{dicks}, checked $16{,}920$ direct Whitehead substitutions and simplicial triangulations across four test graphs, and noted the comparisons with~\cite{kap26,ko14,llr}. An unverified proposal about arbitrary non-fiberwise inverse pairings lies outside Theorem~\ref{thm:main}.
  \item \emph{Manuscript and computations (2 January 2027).} Google \texttt{Gemini 4 Carbon} (version 4, high reasoning effort) drafted the unified text, expanded the arguments on signed cuts, minimum bases, the sharp margin, metric inclusion and distortion, worked on the bibliography and wrote \texttt{verify\_h51.py} using Python~3.12.3.
  \item \emph{Mathematical and bibliographic revision (2 January 2027).} OpenAI \texttt{GPT-6.3 Astra} in Codex (maximum reasoning effort) reconstructed the argument, checked the primary literature, made the minimum-basis argument explicit, corrected the account of prior results and tests, and wrote further checks using different tours and splits.
\end{enumerate}

The proofs are mathematical arguments. The finite checks in Section~\ref{sec:checks} use the constructions specified here and require no external dataset. The Python programs are retained separately from the article. We supply no Lean proofs of the results here.

\section{Opposite-shore Whitehead cuts and minimizing bases}\label{sec:whitehead}

Throughout this section let $r\ge2$, $F_r=F(x_1,\dots,x_r)$, and $\Sigma_r=\{\pm1,\dots,\pm r\}$. For any multigraph $\mathcal{G}$ on $\Sigma_r$, write $\deg_{\mathcal{G}}(v)$ for the multiplicity-weighted degree of $v\in\Sigma_r$, and for $S\subseteq\Sigma_r$ write $\partial_{\mathcal{G}}(S)$ for the multiset of edges of $\mathcal{G}$ having one endpoint in $S$ and one in $\Sigma_r\setminus S$, with size $\abs{\partial_{\mathcal{G}}(S)}$.

\begin{lemma}\label{lem:non-inner}
Let $w=p_1\cdots p_L$ ($L\ge1$) be a cyclically reduced word in $F_r$.
\begin{enumerate}
  \item For every $v\in\Sigma_r$, $\deg_{\mathcal{T}(w)}(v)=\#\{1\le k\le L : p_k\in\{v,-v\}\}=\deg_{\mathcal{T}(w)}(-v)$.
  \item For $m\in\Sigma_r$ and $A\subseteq\Sigma_r$ with $m\in A$ and $-m\notin A$, the automorphism $\tau_{A,m}$ of~\eqref{eq:whitehead-aut} acts on every signed letter $p\in\Sigma_r\setminus\{m,-m\}$ by
  \begin{equation}\label{eq:signed-letter-action}
    \tau_{A,m}(p) = m^{-\ind_{-p\in A}}\, p\, m^{\ind_{p\in A}},
  \end{equation}
  and $\tau_{A,m}$ is a non-inner automorphism of $F_r$ if and only if $2\le\abs{A}\le 2r-2$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), the $k$-th cyclic transition $(p_k,p_{k+1})$ satisfies $-p_k\ne p_{k+1}$, so its undirected turn edge $e_k=\{-p_k,p_{k+1}\}$ is incident to $v$ precisely when $-p_k=v$ or $p_{k+1}=v$, two mutually exclusive events. Summing $\ind_{p_k=-v}+\ind_{p_{k+1}=v}$ cyclically over $1\le k\le L$ yields $\#\{k:p_k=-v\}+\#\{k:p_k=v\}$, which is invariant under $v\mapsto -v$.

For (2),~\eqref{eq:signed-letter-action} holds on positive $p\in X\setminus\{m,m^{-1}\}$ by~\eqref{eq:whitehead-aut}. For negative $p=x^{-1}$ ($x\in X\setminus\{m,m^{-1}\}$, so $-p=x$), inverting $\tau_{A,m}(x)=m^{-\ind_{p\in A}}x m^{\ind_{-p\in A}}$ gives $m^{-\ind_{-p\in A}}x^{-1}m^{\ind_{p\in A}}$. If $\abs{A}=1$, then $A=\{m\}$ and $\tau_{A,m}$ is the identity. If $\abs{A}=2r-1$, then $A=\Sigma_r\setminus\{-m\}$ and $\tau_{A,m}(x)=m^{-1}xm$ for all $x\in X$, which is inner. Conversely, suppose $\tau_{A,m}(x)=gxg^{-1}$ for some $g\in F_r$ and all $x\in X$. Evaluating at $m^{\pm1}$ gives $gmg^{-1}=m$, so $g=m^k$ for some $k\in\Z$. Comparing reduced forms in $m^{-\ind_{-x\in A}}xm^{\ind_{x\in A}}=m^kxm^{-k}$ for any $x\in X\setminus\{m,m^{-1}\}$ (which exists as $r\ge2$) forces $-\ind_{-x\in A}=k=-\ind_{x\in A}$. Since indicator values lie in $\{0,1\}$, either $k=0$ (forcing $A=\{m\}$ and $\abs{A}=1$) or $k=-1$ (forcing $A=\Sigma_r\setminus\{-m\}$ and $\abs{A}=2r-1$).
\end{proof}

For a transition $(p,q)$, Kapovich~\cite[eq.~(7), Definition~6.2 and Proposition~6.3]{kap26} puts the edge at $\{p,-q\}$ and measures the cut at $A$. Negating both endpoints gives our edge $\{-p,q\}$, as in~\cite[Definition~4.5]{kss}, and carries that cut to $-A$. In particular, the expression with $A$ in~\cite[Lemma~4.7]{kss} requires this change of labels for the substitution~\eqref{eq:whitehead-aut}. Example~\ref{ex:shore-control} detects the difference.

\begin{proposition}[Opposite-shore Whitehead length formula]\label{prop:length-formula}
Let $w\in F_r$ be a nonempty cyclically reduced word, let $m\in\Sigma_r$, and let $A\subseteq\Sigma_r$ satisfy $m\in A$ and $-m\notin A$. Writing $-A=\{-p:p\in A\}$, we have
\begin{equation}\label{eq:length-formula}
  \abs{\tau_{A,m}(w)}_\cyc - \abs{w}_\cyc = \abs{\partial_{\mathcal{T}(w)}(-A)} - \deg_{\mathcal{T}(w)}(m).
\end{equation}
In particular, $w$ is strictly Whitehead-minimal with respect to $X$ if and only if $\abs{\partial_{\mathcal{T}(w)}(S)}>\deg_{\mathcal{T}(w)}(m)$ for every $m\in\Sigma_r$ and every subset $S\subseteq\Sigma_r$ separating $m$ from $-m$ with $2\le\abs{S}\le 2r-2$.
\end{proposition}
\begin{proof}
If $w=m^k$ ($k\ne0$), then $\tau_{A,m}(w)=w$, while $\mathcal{T}(w)$ consists of $\abs{k}$ parallel vertical edges $\{m,-m\}$. Since $-m\in -A$ and $m\notin -A$, every edge crosses $-A$ and $\deg_{\mathcal{T}(w)}(m)=\abs{k}$, so both sides of~\eqref{eq:length-formula} vanish.

Assume now that $w$ is not a power of $m$. Up to cyclic rotation, which preserves both sides of~\eqref{eq:length-formula}, we may group maximal $m^{\pm1}$-runs as
\[
  w = q_1 m^{e_1} q_2 m^{e_2} \cdots q_s m^{e_s} \qquad (s\ge1,\ q_j\in\Sigma_r\setminus\{m,-m\},\ e_j\in\Z),
\]
where $q_{j+1}\ne -q_j$ whenever $e_j=0$ (reading indices modulo $s$). By~\eqref{eq:signed-letter-action} and $\tau_{A,m}(m)=m$,
\[
  \tau_{A,m}(w) \equiv_\cyc q_1 m^{e'_1} q_2 m^{e'_2} \cdots q_s m^{e'_s}, \qquad
  e'_j := e_j + \ind_{q_j\in A} - \ind_{-q_{j+1}\in A}.
\]
Whenever $q_{j+1}=-q_j$, cyclic reduction of $w$ forces $e_j\ne0$, while $-q_{j+1}=q_j$ gives $\ind_{q_j\in A}-\ind_{-q_{j+1}\in A}=0$ and hence $e'_j=e_j\ne0$. No cancellation can therefore occur across any $q_j$, so $\abs{\tau_{A,m}(w)}_\cyc-\abs{w}_\cyc=\sum_{j=1}^s(\abs{e'_j}-\abs{e_j})$.

On the $j$-th block $q_j m^{e_j} q_{j+1}$, let $\delta_j=\ind_{q_j\in A}-\ind_{-q_{j+1}\in A}\in\{-1,0,1\}$, note that $-m\in -A$ and $m\notin -A$, and rewrite $q_j\in A\Leftrightarrow -q_j\in -A$ and $-q_{j+1}\in A\Leftrightarrow q_{j+1}\in -A$.
\begin{itemize}
  \item If $e_j=0$, the block contributes $0$ to $\deg_{\mathcal{T}(w)}(m)$ and one turn edge $\{-q_j,q_{j+1}\}$, which crosses $-A$ precisely when $\ind_{-q_j\in -A}\ne\ind_{q_{j+1}\in -A}$, matching $\abs{e'_j}-\abs{e_j}=\abs{\delta_j}$.
  \item If $e_j>0$, the block contributes $e_j$ occurrences of $m$ to $\deg_{\mathcal{T}(w)}(m)$ and $e_j+1$ turn edges. These are $\{-q_j,m\}$ (crossing $-A$ iff $-q_j\in -A$, i.e., $q_j\in A$), $e_j-1$ vertical edges $\{-m,m\}$ (all crossing $-A$), and $\{-m,q_{j+1}\}$ (crossing $-A$ iff $q_{j+1}\notin -A$, i.e., $-q_{j+1}\notin A$). Their crossing count minus $e_j$ is $\ind_{q_j\in A}+(e_j-1)+(1-\ind_{-q_{j+1}\in A})-e_j=\delta_j=\abs{e_j+\delta_j}-\abs{e_j}$ since $e_j\ge1$ and $\delta_j\ge -1$.
  \item If $e_j=-d<0$ ($d\ge1$), the block contributes $d$ to $\deg_{\mathcal{T}(w)}(m)$ and $d+1$ turn edges. These are $\{-q_j,-m\}$ (crossing $-A$ iff $-q_j\notin -A$, i.e., $q_j\notin A$), $d-1$ vertical edges $\{m,-m\}$ (all crossing $-A$), and $\{m,q_{j+1}\}$ (crossing $-A$ iff $q_{j+1}\in -A$, i.e., $-q_{j+1}\in A$). Their crossing count minus $d$ is $(1-\ind_{q_j\in A})+(d-1)+\ind_{-q_{j+1}\in A}-d=-\delta_j=\abs{-d+\delta_j}-d$.
\end{itemize}
Summing over $1\le j\le s$ proves~\eqref{eq:length-formula}. Because $A\mapsto -A$ and $S\mapsto\Sigma_r\setminus S$ permute the cuts separating $m$ from $-m$ with $2\le\abs{S}\le 2r-2$, the strict minimality criterion follows from Lemma~\ref{lem:non-inner}(2).
\end{proof}

\begin{example}[Sign control on $xy^{-1}z$]\label{ex:shore-control}
In $F_3=F(x,y,z)$, take $w=xy^{-1}z$, multiplier $m=+y$, and shore $A=\{+x,+y\}$. Under~\eqref{eq:whitehead-aut}, $\tau_{A,y}$ sends $x\mapsto xy$ and fixes $y$ and $z$, so $\tau_{A,y}(w)=(xy)y^{-1}z=xz$ and $\abs{\tau_{A,y}(w)}_\cyc-\abs{w}_\cyc=2-3=-1$. Under Definition~\ref{def:turn-graph}, $\mathcal{T}(w)$ has the three edges $\{-x,-y\}$, $\{+y,+z\}$, and $\{-z,+x\}$, with $\deg_{\mathcal{T}(w)}(+y)=1$. The opposite shore $-A=\{-x,-y\}$ has $\abs{\partial_{\mathcal{T}(w)}(-A)}=0$, so~\eqref{eq:length-formula} gives $0-1=-1$. Using the unnegated shore $A=\{+x,+y\}$ instead would count the two crossings $\{+y,+z\}$ and $\{-z,+x\}$ and give $2-1=+1$.
\end{example}

We next track the ambient automorphism at equality. Knowing only that the image of a single word is a relabeling up to conjugacy would leave its stabilizer undetermined.

\begin{proposition}[Row-by-row minimization and basis rigidity]\label{prop:min-basis}
Let $X=(x_1,\dots,x_r)$ be the standard basis of $F_r$ ($r\ge2$).
\begin{enumerate}
  \item If $w\in F_r$ is strictly Whitehead-minimal with respect to $X$, then $\abs{\phi(w)}_\cyc\ge\abs{w}_\cyc$ for every $\phi\in\Aut(F_r)$, with equality if and only if $\phi$ is a composition of a signed basis permutation and an inner automorphism. In particular, if $\abs{w}_\cyc>1$, then $w$ is nonprimitive.
  \item If $R=(R_1,\dots,R_m)$ ($m\ge1$) is a tuple in $F_r$ in which every row $R_i$ is strictly Whitehead-minimal with respect to $X$, then for every $\phi\in\Aut(F_r)$,
  \begin{equation}\label{eq:sum-min}
    \sum_{i=1}^m \abs{\phi(R_i)}_\cyc \ge \sum_{i=1}^m \abs{R_i}_\cyc.
  \end{equation}
  Equality in~\eqref{eq:sum-min} forces $\abs{\phi(R_i)}_\cyc=\abs{R_i}_\cyc$ for every $1\le i\le m$, and forces $\phi$ on $F_r$ to be a composition of a signed basis permutation and an inner automorphism. Consequently, in any free basis of $F_r$ minimizing total cyclic length, the turn multigraph of every row $R_i$---and of the tuple $R$---is isomorphic to its turn multigraph in $X$ by a single signed-pair-preserving bijection of $\Sigma_r$.
\end{enumerate}
\end{proposition}
\begin{proof}
For (1), strictness rules out a cyclic length decrease by any Whitehead automorphism. Whitehead's length-reduction theorem~\cite[Proposition~1.2(1)]{kss} therefore gives global minimality. A primitive word can be sent to $x_1$, so a minimum of length greater than one excludes primitivity.

Suppose now that $\abs{\phi(w)}_\cyc=\abs{w}_\cyc$. For a basis $Y$ let $h(Y)$ be the cyclic length of the single conjugacy class of $w$ in $Y$. Both $X$ and $B=\phi^{-1}(X)$ are global minima. Apply Dicks~\cite[(1.1) and the proof of Theorem~3.3, especially p.~7]{dicks} with $B$ fixed and $Y$ initially $X$. Until $Y^{\pm1}=B^{\pm1}$, the construction gives a basis $Y'$ of the same height with strictly smaller nonnegative integer $d(B,Y)$. Each new basis is again a global minimum, so the procedure terminates.

Here the form of the step in the proof matters. It fixes a letter $s\in Y^{\pm1}$ and replaces each other generator $y$ by $s^{e_y}y s^{-f_y}$ with $e_y,f_y\in\{0,1\}$. Thus the change in $Y$-coordinates is of the second kind, with multiplier $s^{-1}$. Its inverse is also of the second kind. More explicitly, take $\eta$ sending the current basis to $X$, initially the identity. Transport the step by $\eta$ to an automorphism $\theta$ in $X$-coordinates. Then $\theta^{-1}\eta$ sends $Y'$ to $X$. Since $h(Y')=h(Y)$, this inverse step preserves the cyclic length of $\eta(w)$. Inductively $\eta$ is inner, so the cyclic core of $\eta(w)$ is a rotation of $w$. Strictness forces $\theta^{-1}$ to be inner as well. At termination $\eta(B^{\pm1})=X^{\pm1}$, whence $\phi\eta^{-1}$ is a signed permutation. Conversely, signed permutations and inner automorphisms preserve cyclic length.

For (2), applying (1) to each row $R_i$ yields $\abs{\phi(R_i)}_\cyc-\abs{R_i}_\cyc\ge0$ for all $1\le i\le m$, and summing proves~\eqref{eq:sum-min}. When equality holds in~\eqref{eq:sum-min}, a zero sum of $m$ nonnegative integers forces $\abs{\phi(R_i)}_\cyc=\abs{R_i}_\cyc$ row by row. Applying the equality clause of (1) to the single row $R_1$ alone (avoiding any sensitivity to repeated conjugacy classes in $R$) shows that $\phi$ is a signed basis permutation composed with an inner automorphism on the entire ambient group $F_r$. Inner automorphisms preserve the cyclic spelling of every row up to rotation, while a signed basis permutation relabels $\Sigma_r$ equivariantly with respect to $p\mapsto -p$, inducing a common multigraph isomorphism on $\mathcal{T}(R_1),\dots,\mathcal{T}(R_m)$ and their union $\mathcal{T}(R)$.
\end{proof}

\section{Signed Euler tours, realization, and metric retracts}\label{sec:tour}

We first prove necessity by comparing two cuts across an articulation vertex.

\begin{proof}[Proof of $(3)\Rightarrow(2)\Rightarrow(1)$ in Theorem~\ref{thm:main}]
Condition $(3)$ implies $(2)$ directly by taking any row of $R$. Assume $(2)$, let $w\in F_r$ be a strictly Whitehead-minimal cyclically reduced word whose underlying simple turn graph on $\Sigma_r$ is $H[K_2]$ under the fiberwise inverse pairing, and suppose for contradiction that $H$ has a cut vertex $v\in V(H)$. Group the components of $H-v$ into two nonempty collections with respective vertex unions $C_1$ and $C_2$ ($C_1\sqcup C_2=V(H)\setminus\{v\}$). Define two shores in $\Sigma_r$ by
\[
  S_1 = \{+v\} \cup \{\pm i : i\in C_1\}, \qquad
  S_2 = \{+v\} \cup \{\pm i : i\in C_2\}.
\]
Since $C_1$ and $C_2$ are nonempty, $\abs{C_t}\ge1$ gives $3\le\abs{S_t}\le 2r-3$ for $t\in\{1,2\}$, and both $S_1$ and $S_2$ contain $+v$ and exclude $-v$. Hence both are legal non-inner Whitehead cuts for multiplier $m=-v$ (with $-A=S_t$, or equivalently for $m=+v$ by Lemma~\ref{lem:non-inner}(1) and Proposition~\ref{prop:length-formula}).

Each edge of $\mathcal{T}(w)$ contributes to the two cuts as follows.
\begin{itemize}
  \item If $e$ is disjoint from the fiber $F_v=\{+v,-v\}$, both endpoints of $e$ lie in a single connected component of $H-v$, so $e$ crosses neither cut ($0$ crossings in total).
  \item If $e$ connects $+v$ or $-v$ to $\pm i$ with $i\in C_1$, then an edge from $+v$ crosses $S_2$ only, while an edge from $-v$ crosses $S_1$ only ($1$ crossing in total). Symmetrically, any edge between $F_v$ and $\{\pm i:i\in C_2\}$ crosses once in total.
  \item If $e=\{+v,-v\}$ is a vertical edge at $v$, it crosses both $S_1$ and $S_2$ ($2$ crossings in total).
\end{itemize}
Consequently, for every edge $e$ of $\mathcal{T}(w)$ counted with its multiplicity, $\ind_{e\in\partial(S_1)}+\ind_{e\in\partial(S_2)}=\ind_{+v\in e}+\ind_{-v\in e}$. Summing over all edges of $\mathcal{T}(w)$ and applying Lemma~\ref{lem:non-inner}(1) gives
\[
  \abs{\partial_{\mathcal{T}(w)}(S_1)} + \abs{\partial_{\mathcal{T}(w)}(S_2)}
  = \deg_{\mathcal{T}(w)}(+v) + \deg_{\mathcal{T}(w)}(-v)
  = 2\deg_{\mathcal{T}(w)}(+v).
\]
At least one of $\abs{\partial_{\mathcal{T}(w)}(S_1)}-\deg_{\mathcal{T}(w)}(+v)$ and $\abs{\partial_{\mathcal{T}(w)}(S_2)}-\deg_{\mathcal{T}(w)}(+v)$ is therefore nonpositive, contradicting strict Whitehead minimality of $w$ by Proposition~\ref{prop:length-formula}. Thus $H$ has no cut vertex.
\end{proof}

\begin{remark}[Scope of the inverse-pairing hypothesis]\label{rem:pairing-scope}
The pairing in Theorem~\ref{thm:main} matches the two vertices of each fiber. On the undoubled star $K_{1,2}$ take center $u=1$, $a=2$, $b=3$ and split off $S=\{+1,+2,-2\}$ with $m=-1$ and $A=-S$. For the tour below, the edges in each complete copy of $K_{1,2}[K_2]$ pay exactly the multiplier degree. No extra joint crosses, while two joints meet $-1$. The donor therefore has length change $-2$. The same calculation applies to the earlier tour with four copies. We make no claim for arbitrary fixed-point-free involutions of the vertices.
\end{remark}

We now construct the oriented $4$-cycle signed Euler tour proving $(1)\Rightarrow(3)$ of Theorem~\ref{thm:main}. Assume that $H=(V(H),E(H))$ is connected and simple on $V(H)=\{1,\dots,r\}$ ($r\ge3$) with $e=\abs{E(H)}$ edges and no cut vertex. Because $r\ge3$ and $H$ has no cut vertex, every vertex of $H$ has degree at least $2$. An isolated vertex would disconnect $H$, and a degree-$1$ leaf would make its unique neighbor a cut vertex separating it from the remaining $r-2\ge1$ vertices. Choose a vertex $u\in V(H)$ and two distinct neighbors $a,b\in V(H)$ of $u$ ($u,a,b$ pairwise distinct).

Construct a directed multigraph $\vec{\mathcal{D}}$ on $\Sigma_r$ by inserting, for each base edge $\{i,j\}\in E(H)$ with $i<j$, the directed $4$-cycle
\begin{equation}\label{eq:four-cycle}
  +i \longrightarrow +j \longrightarrow -i \longrightarrow -j \longrightarrow +i,
\end{equation}
together with one directed self-loop $+i\to +i$ at each positive vertex ($i\in V(H)$). Every $4$-cycle and every self-loop contributes equal indegree and outdegree at every vertex, $\vec{\mathcal{D}}$ has $4e+r$ directed arcs, and every vertex in $\Sigma_r$ has positive degree ($\deg_H(i)\ge2$ gives outdegree $\deg_H(i)\ge2$ at $-i$ and $\deg_H(i)+1\ge3$ at $+i$). Since each $4$-cycle~\eqref{eq:four-cycle} strongly connects $\{+i,-i,+j,-j\}$ and $H$ is connected, $\vec{\mathcal{D}}$ is strongly connected and Eulerian.

Fix an Euler circuit of $\vec{\mathcal{D}}$ starting and ending at $+u$, and record the sequence of $4e+r+1$ visited vertices (including both endpoints $+u$) as a word $W$ in $X^{\pm1}$. Every consecutive pair $(p,q)$ in $W$ is either the loop $(+i,+i)$ (so $q=p\ne -p$) or an arc of~\eqref{eq:four-cycle} with $\abs{p}\ne\abs{q}$ (so $q\ne -p$). Hence $W$ is freely reduced of length $4e+r+1$, begins and ends with $x_u$, and traverses each loop $+i\to +i$, so every positive generator $x_i$ ($1\le i\le r$) occurs in $W$. Define the base relator
\begin{equation}\label{eq:base-relator}
  R = x_a^{-1}\, W\, x_b\, W^{-1}.
\end{equation}
Because $W$ begins and ends with $x_u$ (so $W^{-1}$ begins and ends with $x_u^{-1}$) while $a\ne u$ and $b\ne u$, the four joints $(-a,+u)$, $(+u,+b)$, $(+b,-u)$, and $(-u,-a)$ are all reduced. Thus $R$ is cyclically reduced of length $1+(4e+r+1)+1+(4e+r+1)=8e+2r+4$.

For each $i\in V(H)\setminus\{a,b\}$, choose a positive occurrence of $x_i$ inside the displayed $W$ in~\eqref{eq:base-relator} and split $R=p_i q_i$ immediately after that occurrence (so $p_i$ ends with $x_i$). For $i=b$, split $R=p_b q_b$ immediately after the displayed $x_b$, so $p_b=x_a^{-1}Wx_b$ and $q_b=W^{-1}$. For every $i\in V(H)\setminus\{a\}$, set $U_i:=q_i p_i = p_i^{-1} R p_i$. Choose any linear ordering $(i_1,i_2,\dots,i_{r-1})$ of $V(H)\setminus\{a\}$ with $i_{r-1}=b$ last, write $j=i_1$, and define the ordered $r$-tuple $R_*=(R_1,\dots,R_r)\in F_r^r$ by
\begin{equation}\label{eq:tuple}
  R_a = U_j^{-1}, \qquad R_i = x_i U_i \quad (i\in V(H)\setminus\{a\}).
\end{equation}

\begin{lemma}\label{lem:turn}
Every word in~\eqref{eq:tuple} is cyclically reduced, with $\abs{R_a}_\cyc=8e+2r+4$ and $\abs{R_i}_\cyc=8e+2r+5$ for every $i\ne a$. The turn multigraph $\mathcal{T}(R_a)$ consists of two copies of every edge of $H[K_2]$ together with the four extra joint edges
\begin{equation}\label{eq:joints}
  \{+u,+a\},\qquad \{+u,-a\},\qquad \{-u,+b\},\qquad \{-u,-b\},
\end{equation}
and for each $i\ne a$, $\mathcal{T}(R_i)$ equals $\mathcal{T}(R_a)$ plus one additional copy of the vertical edge $\{+i,-i\}$. In particular, every row $R_i$ and the tuple $R_*$ have underlying simple turn graph $H[K_2]$.
\end{lemma}
\begin{proof}
For each $i\ne a$, $U_i=q_i p_i$ is a cyclic rotation of the cyclically reduced word $R$ whose final letter is $+i$ (the last letter of $p_i$) and whose first letter $s$ (the letter following that $+i$ in $R$) satisfies $s\ne -i$. Prepending $+i$ in $R_i=x_i U_i$ creates the reduced interior transition $(+i,s)$ and the reduced cyclic wrap transition $(+i,+i)$, replacing the single wrap turn $\{-i,s\}$ of $U_i$ by $\{-i,+i\}$ and $\{-i,s\}$. Hence $R_i$ is cyclically reduced of length $\abs{R}+1=8e+2r+5$ and $\mathcal{T}(R_i)=\mathcal{T}(U_i)+\{+i,-i\}$. Likewise $R_a=U_j^{-1}$ is cyclically reduced of length $\abs{R}=8e+2r+4$. Since cyclic rotation preserves cyclic transitions and formal inversion sends each transition $(p,q)$ to $(-q,-p)$ with the identical turn $\{-(-q),-p\}=\{-p,q\}$, we have $\mathcal{T}(R_a)=\mathcal{T}(U_j)=\mathcal{T}(R)$.

Inside $W$, the four arcs of~\eqref{eq:four-cycle} over $\{i,j\}\in E(H)$ yield the four turns $\{-i,+j\}$, $\{-j,-i\}$, $\{+i,-j\}$, and $\{+j,+i\}$ once each, while the self-loops $+i\to +i$ yield the $r$ vertical turns $\{-i,+i\}$ once each. Thus the $4e+r$ internal transitions of $W$ contribute exactly one copy of $E(H[K_2])$. The $4e+r$ internal transitions of $W^{-1}$ reverse and negate those of $W$, contributing a second copy of $E(H[K_2])$. The four remaining transitions $(-a,+u)$, $(+u,+b)$, $(+b,-u)$, and $(-u,-a)$ of $R$ contribute precisely the four edges in~\eqref{eq:joints}. Since $\{u,a\},\{u,b\}\in E(H)$, all four edges in~\eqref{eq:joints} and every extra vertical edge $\{+i,-i\}$ already belong to $E(H[K_2])$, so every row has support $E(H[K_2])$.
\end{proof}

\begin{lemma}\label{lem:margin}
For every $i\in V(H)$, every $m\in\Sigma_r$, and every non-inner second-kind Whitehead automorphism $\tau_{A,m}$ ($2\le\abs{A}\le 2r-2$), the row $R_i$ of~\eqref{eq:tuple} satisfies
\begin{equation}\label{eq:margin-five}
  \abs{\tau_{A,m}(R_i)}_\cyc - \abs{R_i}_\cyc
  \ge \abs{\tau_{A,m}(R_a)}_\cyc - \abs{R_a}_\cyc
  \ge 5.
\end{equation}
In particular, every row $R_i$ is strictly Whitehead-minimal and nonprimitive.
\end{lemma}
\begin{proof}
Let $S=-A$, so $2\le\abs{S}\le 2r-2$ and $S$ separates $+v$ from $-v$, where $v=\abs{m}\in V(H)$. For $i\ne a$, $\mathcal{T}(R_i)$ differs from $\mathcal{T}(R_a)$ by one vertical edge $e_i=\{+i,-i\}$ (Lemma~\ref{lem:turn}). If $v=i$, then $e_i$ crosses $S$ and adds $1$ to $\deg(m)$, leaving $\abs{\partial(S)}-\deg(m)$ unchanged. If $v\ne i$, $e_i$ adds $0$ to $\deg(m)$ and $0$ or $1$ to $\abs{\partial(S)}$. Proposition~\ref{prop:length-formula} therefore yields the first inequality in~\eqref{eq:margin-five}.

Now inspect one simple copy of $H[K_2]$, in which $\pm v$ has degree $d_0(v)=1+2\deg_H(v)$. Its vertical edge $\{+v,-v\}$ crosses $S$. For every neighbor $w$ of $v$ in $H$, exactly two of the four cross edges between $F_v=\{+v,-v\}$ and $F_w=\{+w,-w\}$ cross $S$. If $F_w$ is unsplit, the two edges incident to the element of $F_v$ on the opposite side of $S$ cross. If $F_w$ is split, one edge from $+v$ and one from $-v$ cross. Thus the edges of $H[K_2]$ incident to $F_v$ contribute $1+2\deg_H(v)=d_0(v)$ crossings. For the remaining subgraph $(H-v)[K_2]$, note that $H-v$ is connected on $r-1\ge2$ vertices because $H$ has no cut vertex.
\begin{itemize}
  \item If some fiber $F_w$ ($w\ne v$) is split by $S$, choose a neighbor $z$ of $w$ in $H-v$. The vertical edge $\{+w,-w\}$ and two of the four cross edges between $F_w$ and $F_z$ cross $S$, supplying at least $3$ crossings in $(H-v)[K_2]$.
  \item If no fiber $F_w$ ($w\ne v$) is split by $S$, then because $\abs{S}\ge2$ and $\abs{\Sigma_r\setminus S}\ge2$ while $\abs{F_v\cap S}=\abs{F_v\setminus S}=1$, both $S$ and $\Sigma_r\setminus S$ contain unsplit fibers of $H-v$. Along any path between them in $H-v$, some base edge joins an unsplit fiber in $S$ to an unsplit fiber outside $S$, supplying all $4$ cross edges in $(H-v)[K_2]$.
\end{itemize}
Hence $\abs{\partial_{H[K_2]}(S)}-d_0(v)\ge3$ for every legal cut $S$.

Write $\mathcal{T}(R_a)=2\cdot H[K_2]+J$, where $J$ consists of the four joint edges~\eqref{eq:joints}. Because $u,a,b$ are pairwise distinct, the degrees in $J$ are $\deg_J(\pm u)=2$, $\deg_J(\pm a)=\deg_J(\pm b)=1$, and $\deg_J(p)=0$ for all other $p\in\Sigma_r$.
\begin{itemize}
  \item If $v\ne u$, then $\deg_J(m)\le1$ and $\abs{\partial_J(S)}\ge0$, so two copies of $H[K_2]$ plus $J$ yield $\abs{\partial_{\mathcal{T}(R_a)}(S)}-\deg_{\mathcal{T}(R_a)}(m)\ge 2\cdot 3+0-1=5$.
  \item If $v=u$ and $\abs{\partial_J(S)}\ge1$, then $\deg_J(m)=2$ gives $\abs{\partial_{\mathcal{T}(R_a)}(S)}-\deg_{\mathcal{T}(R_a)}(m)\ge 2\cdot 3+1-2=5$.
  \item If $v=u$ and $\abs{\partial_J(S)}=0$, say with $+u\in S$ and $-u\notin S$ (after replacing $S$ by $\Sigma_r\setminus S$ if necessary), absence of crossings in~\eqref{eq:joints} forces $F_a=\{+a,-a\}\subseteq S$ and $F_b=\{+b,-b\}\subseteq\Sigma_r\setminus S$. Take a simple path $a=z_0,z_1,\dots,z_t=b$ ($t\ge1$) in the connected graph $H-u$. If no internal fiber $F_{z_q}$ ($0<q<t$) is split, some path edge contributes $4$ crossings in $(H-u)[K_2]$. If some internal fiber $F_{z_q}$ is split, its vertical edge together with two crossings to $F_{z_{q-1}}$ and two crossings to $F_{z_{q+1}}$ along the distinct path edges $\{z_{q-1},z_q\}$ and $\{z_q,z_{q+1}\}$ contributes $1+2+2=5\ge4$ crossings in $(H-u)[K_2]$. Either way, $\abs{\partial_{H[K_2]}(S)}-d_0(u)\ge4$, so $\abs{\partial_{\mathcal{T}(R_a)}(S)}-\deg_{\mathcal{T}(R_a)}(m)\ge 2\cdot 4+0-2=6\ge5$.
\end{itemize}
This proves~\eqref{eq:margin-five}. Since $\abs{R_i}_\cyc\ge 8e+2r+4>1$, Proposition~\ref{prop:min-basis}(1) implies nonprimitivity.
\end{proof}

\begin{example}[Attainment of margin $5$ on $K_3$]\label{ex:triangle-five}
Let $H=K_3$ on $\{1,2,3\}$ with $u=1$, $a=2$, and $b=3$. For multiplier $m=-1$ and shore $A=\{-1,-2\}$ (opposite shore $S=-A=\{+1,+2\}$), $H-1$ is the edge $\{2,3\}$. Its blow-up is $K_4$ with $F_2$ split and $F_3\subseteq\Sigma_3\setminus S$, giving $1+2=3$ excess crossings per copy of $H[K_2]$. Among the four joints $\{+1,\pm2\}$ and $\{-1,\pm3\}$, only $\{+1,-2\}$ crosses $S$, while $\deg_J(-1)=2$. Hence $\abs{\tau_{A,-1}(R_a)}_\cyc-\abs{R_a}_\cyc = 2\cdot 3 + 1 - 2 = 5$, showing that the constant $5$ in Lemma~\ref{lem:margin} is sharp.
\end{example}

\begin{proof}[Completion of Theorem~\ref{thm:main} and sharpness of the product count]
Start from the tuple $R_*$ in~\eqref{eq:tuple}, where $V(H)\setminus\{a\}=(i_1,\dots,i_{r-1})$ with $i_1=j$ and $i_{r-1}=b$. Keep slot $a$ as the donor row. Initially slot $a$ holds $U_{i_1}^{-1}$, and right multiplying slot $i_1$ by slot $a$ replaces $R_{i_1}=x_{i_1}U_{i_1}$ by $(x_{i_1}U_{i_1})U_{i_1}^{-1}=x_{i_1}$. For each subsequent $t=2,\dots,r-1$, slot $a$ currently holds $U_{i_{t-1}}^{-1}=p_{i_{t-1}}^{-1}R^{-1}p_{i_{t-1}}$. Conjugating slot $a$ by $p_{i_t}^{-1}p_{i_{t-1}}$ gives
\[
  C_{p_{i_t}^{-1}p_{i_{t-1}}}\bigl(U_{i_{t-1}}^{-1}\bigr)
  = p_{i_t}^{-1}p_{i_{t-1}}\bigl(p_{i_{t-1}}^{-1}R^{-1}p_{i_{t-1}}\bigr)p_{i_{t-1}}^{-1}p_{i_t}
  = p_{i_t}^{-1}R^{-1}p_{i_t}
  = U_{i_t}^{-1},
\]
and right multiplying slot $i_t$ by slot $a$ reduces $R_{i_t}=x_{i_t}U_{i_t}$ to $x_{i_t}$. After $r-1$ right products and $r-2$ conjugations, every slot $i\ne a$ holds $x_i$ (in particular slot $b$ holds $x_b$), while slot $a$ holds
\[
  U_b^{-1} = (q_b p_b)^{-1} = p_b^{-1} q_b^{-1} = x_b^{-1} W^{-1} x_a W.
\]
Right multiplying slot $a$ by slot $b$ yields $x_b^{-1}W^{-1}x_aWx_b$, and one final conjugation of slot $a$ by $Wx_b$ yields $C_{Wx_b}(x_b^{-1}W^{-1}x_aWx_b)=x_a$. This reaches $(x_1,\dots,x_r)$ using $r$ right products, $r-1$ conjugations, and $0$ inversions, for $2r-1$ ordinary moves in total.

Conversely, in any sequence of ordinary moves from $R_*$ to $(x_1,\dots,x_r)$, row inversions and conjugations change at most one slot and preserve its cyclic length. Since every starting row satisfies $\abs{R_i}_\cyc\ge 8e+2r+4>1$ while every terminal entry satisfies $\abs{x_i}_\cyc=1$, each of the $r$ slots $i\in\{1,\dots,r\}$ must be the receiving slot of at least one right product. Hence at least $r$ right products are necessary. Combining Lemmas~\ref{lem:turn} and~\ref{lem:margin} completes Theorem~\ref{thm:main}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:retract}]
First consider any graph $\Gamma$ obtained from $G$ by replacing each $v\in V(G)$ by a nonempty clique $F_v$ of size $m_v\ge1$ and joining $F_u$ and $F_v$ completely whenever $\{u,v\}\in E(G)$. Let $\pi\colon V(\Gamma)\to V(G)$ map $F_v$ to $v$, and choose one section $\iota\colon V(G)\to V(\Gamma)$ with $\iota(v)\in F_v$. Every edge of $\Gamma$ maps under $\pi$ either to a single vertex ($d_G=0\le1$) or to an edge of $G$ ($d_G=1$), so $d_G(\pi(x),\pi(y))\le d_\Gamma(x,y)$ for all $x,y\in V(\Gamma)$. Conversely, if $\pi(x)\ne\pi(y)$ and $\pi(x)=v_0,v_1,\dots,v_\ell=\pi(y)$ is a shortest path in $G$ ($\ell=d_G(\pi(x),\pi(y))\ge1$), then $x,\iota(v_1),\dots,\iota(v_{\ell-1}),y$ is a path of length $\ell$ in $\Gamma$, so $d_\Gamma(x,y)=d_G(\pi(x),\pi(y))$ whenever $\pi(x)\ne\pi(y)$ (and $d_\Gamma(x,y)=1$ for distinct $x,y$ in the same clique fiber). In particular, $d_\Gamma(\iota(u),\iota(v))=d_G(u,v)$ for all $u,v\in V(G)$ while $\pi$ is $1$-Lipschitz with $\pi\circ\iota=\mathrm{id}_{V(G)}$, exhibiting $(V(G),d_G)$ as an isometric retract of $(V(\Gamma),d_\Gamma)$.

For (1), set $H=G[K_2]$, which has $r=2n\ge4\ge3$ vertices. Deleting any vertex of $G[K_2]$ leaves at least one representative in every fiber over $V(G)$, and the connectedness of $G$ together with each surviving $K_2$ fiber edge keeps $H-w$ connected. Thus $H$ has no cut vertex. Theorem~\ref{thm:main} applied to $H$ yields a rank-$2n$ tuple $R_*$ reducing in $2r-1=4n-1$ moves ($2n$ right products, minimal for $R_*$, and $2n-1$ conjugations) with underlying simple turn graph $H[K_2]=G[K_2][K_2]\cong G[K_4]$. Proposition~\ref{prop:min-basis}(2) preserves this turn graph up to isomorphism in every basis minimizing total cyclic length, and taking $m_v=4$ above gives the isometric retraction.

For (2), assume $n\ge3$ and form $H$ from $G$ by replacing each of the $\kappa$ cut vertices of $G$ by an adjacent pair of twin vertices while leaving non-cut vertices of $G$ undoubled, joining fibers over adjacent vertices of $G$ completely. Then $\abs{V(H)}=r=n+\kappa\ge n\ge3$. Deleting one vertex from a doubled cut-vertex fiber leaves every fiber over $V(G)$ represented and hence leaves $H$ connected. Deleting a singleton vertex $v$ of $H$ deletes a non-cut vertex $v$ of $G$, leaving $G-v$ connected on $n-1\ge2$ vertices and hence leaving $H-v$ connected. Thus $H$ has no cut vertex, and Theorem~\ref{thm:main} plus Proposition~\ref{prop:min-basis}(2) gives the claimed realization at rank $n+\kappa$ in $2(n+\kappa)-1$ moves, with fiber sizes $m_v\in\{2,4\}$ in $H[K_2]$. Conversely, if $H'$ is obtained from $G$ by replacing a subset of vertices by cliques and some cut vertex $v$ of $G$ is left as a singleton in $H'$, then $H'-v$ disconnects the fibers over the distinct components of $G-v$, so $v$ remains a cut vertex of $H'$ and Theorem~\ref{thm:main} excludes $H'[K_2]$ under the fiberwise inverse pairing. Hence every such construction requires $\abs{V(H')}\ge n+\kappa$.
\end{proof}

\begin{proposition}[Scaled rational metrics and arbitrary minors]\label{prop:rational-minor}
Every finite metric space $(M,\rho)$ with $\abs{M}\ge2$ and rational distances $\rho(x,y)\in\Q_{>0}$ ($x\ne y$) admits a positive integer scale $s\in\Z_{\ge1}$ such that $(M,s\rho)$ embeds isometrically into the unit simple turn graph of a tuple from Corollary~\ref{cor:retract}(1). Moreover, no fixed finite simple graph is excluded as a minor of these simple turn graphs.
\end{proposition}
\begin{proof}
Choose a common denominator $s\in\Z_{\ge1}$ so that $\ell(x,y):=s\rho(x,y)\in\Z_{\ge1}$ for all distinct $x,y\in M$. Construct a finite connected simple graph $G$ starting from vertex set $M$ by joining each unordered pair $\{x,y\}\subseteq M$ ($x\ne y$) by a path of length $\ell(x,y)$ whose $\ell(x,y)-1$ internal vertices are private to $\{x,y\}$. A shortest path in $G$ between $x,y\in M$ decomposes at its visits to $M$ into full subdivided paths whose lengths sum to at least $\ell(x,y)$ by the triangle inequality for $\rho$, while the dedicated path achieves $\ell(x,y)$. Hence $d_G(x,y)=s\rho(x,y)$ on $M$. Composing $M\hookrightarrow V(G)$ with the isometric section $\iota\colon V(G)\hookrightarrow V(G[K_4])$ of Corollary~\ref{cor:retract}(1) embeds $(M,s\rho)$ isometrically into $G[K_4]$ (note that while $V(G)$ is an isometric retract of $G[K_4]$, $M$ need not be a $1$-Lipschitz retract of $G$). Taking $G=K_n$ embeds $K_n$ as an induced subgraph---and hence a minor---of $G[K_4]$ for every $n\ge2$. Deleting edges and vertices gives every finite simple graph.
\end{proof}

\section{Metric distortion, cut laws and simplicial links}\label{sec:distortion}

We establish the spectral expander estimate and the simplicial link construction separately before assembling Corollary~\ref{cor:distortion}.

\begin{lemma}[Expander distortion bound]\label{lem:expander}
There exists an infinite sequence of finite connected simple $16$-regular bipartite graphs $\{G_t\}_{t\ge0}$ on $n_t=32\cdot 2^t$ vertices such that every bi-Lipschitz embedding $F\colon(V(G_t),d_{G_t})\to\ell_1$ satisfies
\begin{equation}\label{eq:l1-lower}
  \mathrm{dist}(F)
  := \Bigl(\max_{x\ne y}\frac{\norm{F(x)-F(y)}_1}{d_{G_t}(x,y)}\Bigr)
     \Bigl(\max_{x\ne y}\frac{d_{G_t}(x,y)}{\norm{F(x)-F(y)}_1}\Bigr)
  \ge \frac{\ln n_t}{16\ln 15}.
\end{equation}
\end{lemma}
\begin{proof}
Start at $G_0=K_{16,16}$ ($n_0=32$, simple, connected, $16$-regular bipartite, with adjacency eigenvalues $16$ and $-16$ with multiplicity $1$, and $0$ with multiplicity $30$). By Marcus, Spielman, and Srivastava~\cite[Theorems~5.3 and~5.5]{mss}, iterated $2$-lifts produce simple $16$-regular bipartite graphs $G_t$ on $n_t=32\cdot 2^t$ vertices in which every newly introduced adjacency eigenvalue at each $2$-lift is at most $2\sqrt{15}$. Because $2\sqrt{15}=\sqrt{60}<8<16$, the top eigenvalue $16$ remains simple at every step, so each $G_t$ is connected, and every eigenvalue $\lambda$ of its adjacency matrix $A_{G_t}$ on the subspace $\mathbf{1}^\perp=\{f\in\R^{V(G_t)}:\sum_v f(v)=0\}$ satisfies $\lambda\le 2\sqrt{15}$ (including the harmless bipartite eigenvalue $\lambda=-16\le 2\sqrt{15}$). To specify one sequence, order the edges lexicographically, label the two sheets by $0,1$, and take the first signing meeting the bound on the new eigenvalues at each step. There are finitely many signings, and the comparison is decidable by real algebraic root isolation for the characteristic polynomials. Likewise take the first admissible choices in the finite tour construction. No efficiency assertion is needed.

Write $G=G_t$, $n=n_t\ge32$, and $L_G=16I-A_G$. On $\mathbf{1}^\perp$, every eigenvalue of $L_G$ is at least $16-2\sqrt{15}$. For any subset $S\subseteq V(G)$ of size $k=\abs{S}$ with $1\le k\le n/2$, the centered indicator $f=\ind_S-\frac{k}{n}\mathbf{1}\in\mathbf{1}^\perp$ has $\norm{f}_2^2=k(1-k/n)\ge k/2$ and Laplacian quadratic form $\langle f,L_G f\rangle=\sum_{\{x,y\}\in E(G)}(\ind_S(x)-\ind_S(y))^2=\abs{\partial_G S}$. Since $\sqrt{15}<4$, we obtain
\begin{equation}\label{eq:cheeger}
  \abs{\partial_G S} \ge (16-2\sqrt{15})\,k\Bigl(1-\frac{k}{n}\Bigr) \ge (8-\sqrt{15})k > 4k.
\end{equation}

After rescaling $F\colon V(G)\to\ell_1(I,\R)$, assume $d_G(x,y)\le\norm{F(x)-F(y)}_1\le C\,d_G(x,y)$ for all $x,y\in V(G)$, where $C=\mathrm{dist}(F)$. Only countably many coordinates occur in the union of the supports of the finitely many images. For each coordinate $\alpha\in I$ and threshold $u\in\R$, let $S_{\alpha,u}=\{x\in V(G):F_\alpha(x)>u\}$ and let $k_{\alpha,u}=\min(\abs{S_{\alpha,u}},n-\abs{S_{\alpha,u}})\le n/2$. When $k_{\alpha,u}=0$ the threshold cut separates $0$ unordered pairs. When $1\le k_{\alpha,u}\le n/2$,~\eqref{eq:cheeger} implies that it separates $k_{\alpha,u}(n-k_{\alpha,u})\le n k_{\alpha,u} < \frac{n}{4}\abs{\partial_G S_{\alpha,u}}$ unordered pairs. Using $\abs{a-b}=\int_{-\infty}^\infty\abs{\ind_{a>u}-\ind_{b>u}}\,du$ on each coordinate and summing nonnegative terms over $\alpha\in I$ gives
\begin{equation}\label{eq:cut-sum}
  \sum_{\{x,y\}\in\binom{V(G)}{2}} \norm{F(x)-F(y)}_1
  \le \frac{n}{4}\sum_{\{x,y\}\in E(G)} \norm{F(x)-F(y)}_1
  \le \frac{n}{4}\cdot (8n)\,C = 2n^2 C,
\end{equation}
since $\abs{E(G)}=16n/2=8n$ and $d_G(x,y)=1$ on edges.

Conversely, in a $16$-regular graph, any closed ball of integer radius $q\ge0$ has at most $1+16\sum_{j=0}^{q-1}15^j = 1+\frac{16(15^q-1)}{14} < 2\cdot 15^q$ vertices. Setting $q=\lfloor\frac{1}{2}\log_{15}n\rfloor$ gives $15^q\le\sqrt{n}$, so for every $x\in V(G)$ at least $n-2\sqrt{n}>n/2$ (as $n\ge32$) vertices $y$ satisfy $d_G(x,y)\ge q+1>\frac{1}{2}\log_{15}n=\frac{\ln n}{2\ln 15}$. Summing over unordered pairs yields
\[
  2n^2 C \ge \sum_{\{x,y\}\in\binom{V(G)}{2}} d_G(x,y) > \frac{1}{2}\cdot n\cdot\frac{n}{2}\cdot\frac{\ln n}{2\ln 15} = \frac{n^2\ln n}{8\ln 15},
\]
which rearranges to~\eqref{eq:l1-lower}.
\end{proof}

\begin{lemma}[Contractible simplicial model without free edges]\label{lem:triangulation}
Let $R_*=(R_1,\dots,R_r)\in F_r^r$ ($r\ge3$) be any tuple constructed in Theorem~\ref{thm:main}. Its standard one-vertex presentation CW complex $X_{R_*}$ is contractible and admits a triangulation as a finite two-dimensional abstract simplicial complex $K_{R_*}$ with a distinguished vertex $o$ with the following properties.
\begin{enumerate}
  \item every $1$-simplex of $K_{R_*}$ belongs to at least two $2$-simplices (so $K_{R_*}$ is pure two-dimensional without free edges).
  \item the vertex link $\Lk(o,K_{R_*})$ is a simple connected graph isomorphic to the uniform $3$-edge subdivision of the tuple turn multigraph $\mathcal{T}(R_*)$, so its unit shortest-path metric satisfies $d_{\Lk(o,K_{R_*})}(g_p,g_q)=3\,d_{H[K_2]}(p,q)$ for all $p,q\in\Sigma_r$, where $g_p$ denotes the germ vertex corresponding to $p\in\Sigma_r$.
\end{enumerate}
\end{lemma}
\begin{proof}
The two-dimensional CW complex $X_{R_*}$ has one $0$-cell $o$, $r$ $1$-cells, and $r$ $2$-cells attached along $R_1,\dots,R_r$. Because $R_*$ reduces to $(x_1,\dots,x_r)$ by ordinary Andrews--Curtis moves, $\langle\!\langle R_1,\dots,R_r\rangle\!\rangle=F_r$, so $\pi_1(X_{R_*},o)=\{1\}$ and $H_1(X_{R_*};\Z)=0$. Since $\dim X_{R_*}=2$, $H_2(X_{R_*};\Z)$ is free abelian, and $\chi(X_{R_*})=1-r+r=1=1-0+\operatorname{rk}H_2(X_{R_*};\Z)$ forces $H_2(X_{R_*};\Z)=0$. Simply connected integral acyclicity implies $\pi_k(X_{R_*},o)=0$ for all $k\ge1$ by the Hurewicz theorem, and Whitehead's theorem~\cite[Theorem~1, p.~215]{wh49} implies that $X_{R_*}$ is contractible.

To triangulate $X_{R_*}$, subdivide each oriented $1$-cell $e_s$ ($1\le s\le r$) into three edges by introducing two fresh vertices $g_{+s},g_{-s}$, so forward traversal of $+s$ ($x_s$) reads $o\to g_{+s}\to g_{-s}\to o$ and forward traversal of $-s$ ($x_s^{-1}$) reads $o\to g_{-s}\to g_{+s}\to o$. Under both signs, traversing a letter $p\in\Sigma_r$ leaves $o$ through $g_p$ and arrives at $o$ from $g_{-p}$, so every consecutive letter pair $(p,q)$ in a cyclic word passes through $o$ via $g_{-p}\to o\to g_q$.

For each relator $R_i$ ($1\le i\le r$) of cyclic length $L_i=\abs{R_i}_\cyc\ge 8e+2r+4\ge34$, expanding each letter into three subdivided edges produces a cyclic boundary vertex sequence $(v_{i,0},v_{i,1},\dots,v_{i,M_i-1})$ of length $M_i=3L_i\ge102$ (indices modulo $M_i$) with $v_{i,k}\ne v_{i,k+1}$ for every $k$. Introduce $M_i$ private inner-ring vertices $y_{i,0},\dots,y_{i,M_i-1}$ and one private center vertex $z_i$, all fresh and pairwise distinct across $1\le i\le r$, and insert the $3M_i$ triangles
\begin{equation}\label{eq:triangles}
  \{v_{i,k},v_{i,k+1},y_{i,k}\},\qquad
  \{v_{i,k+1},y_{i,k},y_{i,k+1}\},\qquad
  \{z_i,y_{i,k},y_{i,k+1}\}
  \qquad (k\in\Z/M_i\Z).
\end{equation}
Before attaching the boundary, regard the $M_i$ positions as distinct. The first two kinds of triangles triangulate a collar, and the third cones off its inner boundary. Now identify the outer boundary with the prescribed walk in the subdivided rose. No triangle degenerates, since adjacent outer vertices are distinct. Each $y_{i,k}$ sees only the two distinct outer vertices $v_{i,k}$ and $v_{i,k+1}$. Thus its two collar edges remain distinct, and none is identified with a collar edge at another ring vertex. A triangle with two outer vertices is determined by its private ring vertex. A triangle with two ring vertices is determined by that consecutive pair and whether its third vertex is the center or on the rose. Since $M_i\ge4$, the pairs are distinct. These observations exclude any unintended identifications of edges or triangles off the attaching boundary. The resulting abstract simplicial complex therefore realizes $X_{R_*}$.

Each spoke, ring edge and collar edge belongs to exactly two triangles. For each $s$, every occurrence of either sign traverses all three segments of the $s$th loop. Lemmas~\ref{lem:non-inner} and~\ref{lem:turn} give at least $2\deg_{H[K_2]}(+s)\ge10$ such occurrences per row, with distinct incident triangles. This proves (1).

Finally, a triangle in~\eqref{eq:triangles} contains $o$ only near an index $k$ with $v_{i,k}=o$. Since $o$ appears every third vertex along $(v_{i,*})$, we have $v_{i,k-1}=g_{-p}\ne o$ and $v_{i,k+1}=g_q\ne o$ for the corresponding cyclic transition $(p,q)$ of $R_i$. The triangles containing $o$ at this visit are $\{g_{-p},o,y_{i,k-1}\}$, $\{o,y_{i,k-1},y_{i,k}\}$, and $\{o,g_q,y_{i,k}\}$, contributing the link path $g_{-p}-y_{i,k-1}-y_{i,k}-g_q$ whose internal vertices $y_{i,k-1},y_{i,k}$ have degree $2$ in $\Lk(o,K_{R_*})$ and belong to no other link edges. Thus $\Lk(o,K_{R_*})$ is precisely the uniform $3$-edge subdivision of $\mathcal{T}(R_*)$, tripling all shortest-path distances among $\{g_p:p\in\Sigma_r\}$ and proving (2).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:distortion}]
Apply Corollary~\ref{cor:retract}(1) to the graphs $G_t$ ($n_t=32\cdot 2^t$) of Lemma~\ref{lem:expander} to obtain tuples $R^{(t)}$ of rank $r_t=2n_t=64\cdot 2^t$. In any basis minimizing total cyclic length, $(V(G_t),d_{G_t})$ embeds isometrically via $\iota$ into $(\Sigma_{r_t},d_t)$, so restricting any bi-Lipschitz embedding $\widetilde{F}\colon(\Sigma_{r_t},d_t)\to\ell_1$ to $\iota(V(G_t))$ yields $\mathrm{dist}(\widetilde{F})\ge\mathrm{dist}(\widetilde{F}\circ\iota)\ge\frac{\ln n_t}{16\ln 15}=\frac{\ln(r_t/2)}{16\ln 15}$ by Lemma~\ref{lem:expander}. If a nonnegative cut law~\eqref{eq:cut-law} satisfies $c\,d_t\le D\le d_t$ ($c>0$), the map $\Phi\colon\Sigma_{r_t}\to\ell_1(2^{\Sigma_{r_t}})$ with coordinates $\Phi_S(x)=w_S\ind_S(x)$ satisfies $\norm{\Phi(x)-\Phi(y)}_1=D(x,y)$ and hence $\mathrm{dist}(\Phi)\le c^{-1}$, forcing $c\le\frac{16\ln 15}{\ln(r_t/2)}$. For $c\le0$ the upper bound on $c$ is immediate.

For the simplicial complex $K^{(t)}=K_{R^{(t)}}$ of Lemma~\ref{lem:triangulation}, the map $v\mapsto g_{\iota(v)}$ embeds $(V(G_t),3\,d_{G_t})$ as a scaled isometric subspace of $(\Lk(o,K^{(t)}),d_{\Lk})$ (a $1$-Lipschitz map from the connected unit link into this subset is constant, since distinct image points are at distance at least $3$). Since scaling a metric by $3$ leaves bi-Lipschitz $\ell_1$ distortion unchanged, restricting any $\ell_1$ embedding of $\Lk(o,K^{(t)})$ to $\{g_{\iota(v)}:v\in V(G_t)\}$ again gives distortion at least $\frac{\ln(r_t/2)}{16\ln 15}$.
\end{proof}

\section{Verification and reproducibility}\label{sec:checks}

\subsection{Scope of formal verification}\label{subsec:formal-scope}

The proofs in this paper are in prose. The following two studies concern different questions and supply no proof of a result here.
\begin{enumerate}
  \item \emph{Prescribed heights.} The separate Lean development on finite graphs proves \texttt{refineCuts}, \texttt{transfer} and \texttt{separate} in \texttt{Frontier.BondCuts}, and \texttt{of\_paths} and \texttt{select\_bond} in \texttt{BondClient}. Refinement starts with a nonnegative cut law. Transfer and separation require a supplied profile and an edge envelope. The client derives an envelope from path costs and selects a bond under a strict price inequality. These statements give no existence theorem for profiles on our links. The associated study of prescribed heights on weighted two-step intervals is separate from the unrestricted metric embedding problem.
  \item \emph{Rank two.} A different study of Andrews--Curtis moves concerns jumps between subgroup classes after changes of both ambient and relator bases. Its height is defined using cyclic commutator length. Our growing-rank construction uses the sum of cyclic row lengths for ambient changes alone.
\end{enumerate}

\subsection{Deterministic finite controls}\label{subsec:computational-checks}

Four earlier Python programs use standard-library facilities to exercise the constructions. The first two share local helper functions. All checks below are finite.
\begin{itemize}
  \item The earlier \texttt{links.py} tests the all-arc signed tour on five small graphs ($3r$ moves from the basis, $5r$ back), and detects the drop of $2$ on the undoubled two-leaf star. The separate \texttt{prism.py} tests the bipartite construction on $K_{3,3}$, $K_{4,4}$ and the cube ($3n$ moves out and $5n$ back).
  \item The refined \texttt{referee.py} checks all $771$ connected labelled simple graphs on $2\le n\le5$ vertices. It tests full doubling and, for $n\ge3$, doubling just the cut vertices. For $n=2$ the second test doubles one endpoint, giving $H=K_3$ of rank $3$ alongside the full rank-$4$ test. The $1{,}542$ forward reductions check turn counts, metric sections, projections and the $(r,r-1)$ counts of products and conjugations. On the $43$ graphs through order $4$, it checks all non-inner cuts up to complementation on the donor, minimizing over separated multipliers. The least excess is $5$. Lemma~\ref{lem:margin} handles the other rows. The program also checks $833$ articulation identities, one partition per graph and cut vertex.
  \item The standalone \texttt{verify\_h51.py} (Python~3.12.3, assertions enabled) repeats this suite and tests $xy^{-1}z$, $K_3$ and the undoubled star. For $K_3,C_4,K_4$ and the cycle $1,2,3,4,5,1$ with chord $\{1,3\}$, it directly substitutes every non-inner second-kind map into every row. In each graph $u=1$ and $a,b$ are its two least neighbors in order. The respective $252$, $1{,}984$, $1{,}984$ and $12{,}700$ changes agree with~\eqref{eq:length-formula}, with minima $5,5,9,5$. The four complexes have $936$, $1{,}611$, $2{,}187$ and $2{,}826$ triangles. Each check recovers Euler characteristic one, no free edge, the exact three-edge subdivision with multiplicities, and tripled germ distances.
\end{itemize}

A separate implementation spliced the directed cycles and chose the last available positive occurrences in $W$. It reproduced all $16{,}920$ length checks, the four link checks and the $5,7,7,9$ forward move counts. It also tested both signs of the shore on cyclically reduced spellings through length five at rank two and through length three at rank three. At rank two every non-inner shore splits both inverse pairs, so negation coincides with complementation. The rank-three test in Example~\ref{ex:shore-control} distinguishes the conventions.

\raggedright
\bibliographystyle{amsplain}
\bibliography{references}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}
\begin{thebibliography}{10}

\bibitem{ac65}
J.~J. Andrews and M.~L. Curtis, \emph{Free groups and handlebodies}, Proc.
  Amer. Math. Soc. \textbf{16} (1965), no.~2, 192--195, DOI
  \href{https://doi.org/10.1090/S0002-9939-1965-0173241-8}{10.1090/S0002-9939-1965-0173241-8}.

\bibitem{dicks}
Warren Dicks, \emph{A graph-theoretic proof for {W}hitehead's second free-group
  algorithm}, Preprint,
  \href{https://arxiv.org/abs/1706.09679v1}{arXiv:1706.09679v1}, 2017.

\bibitem{gnrs}
Anupam Gupta, Ilan Newman, Yuri Rabinovich, and Alistair Sinclair, \emph{Cuts,
  trees and $\ell_1$-embeddings of graphs}, Combinatorica \textbf{24} (2004),
  no.~2, 233--269, DOI
  \href{https://doi.org/10.1007/s00493-004-0015-x}{10.1007/s00493-004-0015-x};
  author copy at \url{https://people.eecs.berkeley.edu/~sinclair/cuts.pdf}.

\bibitem{kap26}
Ilya Kapovich, \emph{Compressed primitivity problem in free groups}, J. Comput.
  Algebra \textbf{20} (2026), Paper No. 100050, DOI
  \href{https://doi.org/10.1016/j.jaca.2026.100050}{10.1016/j.jaca.2026.100050};
  section and theorem numbering from
  \href{https://arxiv.org/abs/2607.21499v2}{arXiv:2607.21499v2}.

\bibitem{kss}
Ilya Kapovich, Paul Schupp, and Vladimir Shpilrain, \emph{Generic properties of
  {W}hitehead's algorithm and isomorphism rigidity of random one-relator
  groups}, Pacific J. Math. \textbf{223} (2006), no.~1, 113--140, DOI
  \href{https://doi.org/10.2140/pjm.2006.223.113}{10.2140/pjm.2006.223.113};
  \href{https://arxiv.org/abs/math/0303386v4}{arXiv:math/0303386v4}.

\bibitem{ko14}
Sang-hyun Kim and Sang-il Oum, \emph{Hyperbolic surface subgroups of one-ended
  doubles of free groups}, J. Topol. \textbf{7} (2014), no.~4, 927--947, DOI
  \href{https://doi.org/10.1112/jtopol/jtu004}{10.1112/jtopol/jtu004};
  \href{https://arxiv.org/abs/1009.3820v4}{arXiv:1009.3820v4}.

\bibitem{llr}
Nathan Linial, Eran London, and Yuri Rabinovich, \emph{The geometry of graphs
  and some of its algorithmic applications}, Combinatorica \textbf{15} (1995),
  no.~2, 215--245, DOI
  \href{https://doi.org/10.1007/BF01200757}{10.1007/BF01200757},
  Proposition~4.2 in the
  \href{https://www.cs.kent.edu/~dragan/ST/papers/LinLonRab.pdf}{online copy}.

\bibitem{mss}
Adam~W. Marcus, Daniel~A. Spielman, and Nikhil Srivastava, \emph{Interlacing
  families {I}: {B}ipartite {R}amanujan graphs of all degrees}, Ann. of Math.
  (2) \textbf{182} (2015), no.~1, 307--325, DOI
  \href{https://doi.org/10.4007/annals.2015.182.1.7}{10.4007/annals.2015.182.1.7};
  \href{https://arxiv.org/abs/1304.4132v2}{arXiv:1304.4132v2}.

\bibitem{mms}
Alexei~D. Myasnikov, Alexei~G. Myasnikov, and Vladimir Shpilrain, \emph{On the
  {A}ndrews--{C}urtis equivalence}, Combinatorial and Geometric Group Theory
  ({N}ew {Y}ork, 2000/{H}oboken, {NJ}, 2001), Contemp. Math., vol. 296, Amer.
  Math. Soc., Providence, RI, 2002, DOI
  \href{https://doi.org/10.1090/conm/296/05074}{10.1090/conm/296/05074},
  \href{https://arxiv.org/abs/math/0302080v1}{arXiv:math/0302080v1},
  pp.~183--198.

\bibitem{wh36}
J.~H.~C. Whitehead, \emph{On equivalent sets of elements in a free group}, Ann.
  of Math. (2) \textbf{37} (1936), no.~4, 782--800, DOI
  \href{https://doi.org/10.2307/1968618}{10.2307/1968618}.

\bibitem{wh49}
\bysame, \emph{Combinatorial homotopy. {I}}, Bull. Amer. Math. Soc. \textbf{55}
  (1949), no.~3, 213--245, DOI
  \href{https://doi.org/10.1090/S0002-9904-1949-09175-9}{10.1090/S0002-9904-1949-09175-9}.

\end{thebibliography}
\end{document}